\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Szlenk index under Lipschitz quotients},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\wst}{weak-star}
\newcommand{\Linf}{\mathcal L_\infty}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Sz}{\operatorname{Sz}}
\newcommand{\Cz}{\operatorname{Cz}}
\newcommand{\Dz}{\operatorname{Dz}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\hgt}{\operatorname{ht}}
\newcommand{\co}{\operatorname{co}}
\newcommand{\LL}{\mathcal L_\Omega}
\newcommand{\dd}{\bar\delta}
\newcommand{\rr}{\bar\rho}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[2]
\title{The Szlenk index under Lipschitz quotients}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that the Szlenk index does not increase under Lipschitz quotients of Banach spaces, with no separability assumption. For the convex Szlenk index we obtain a comparison at every scale, with the scale divided by the distortion of the quotient. The comparison holds for arbitrary transfinite sequences of scales. The metric of any open ball determines which of these iterated convex derivations leave a nonempty set. The proof compares two scalar Lipschitz functions on a finite-dimensional disk and separates their increments in a common transverse direction. We give applications to operators, asymptotic smoothness and Szlenk summability. A separable $\mathcal L_\infty$ space admits a Lipschitz quotient onto a given separable $C(K)$ space exactly when it admits a bounded linear surjection onto it. We also characterize the pairs of separable $C(K)$ spaces admitting an order-preserving bi-Lipschitz bijection.
\end{abstract}

\section{Introduction}

The Szlenk index measures the complexity of fragmenting a dual ball by
\wst{} open sets of small norm diameter. A linear quotient supplies an
adjoint embedding on which both the topology and the norm can be compared.
For a Lipschitz quotient the pullback of a functional is a scalar Lipschitz
function. The question is how much of the transfinite derivation can be
read from these functions.

We use $B_X$ for a closed unit ball and $B(x,r)$ for an open ball. A
Lipschitz quotient $f:X\to Y$ with constants $L,c>0$ satisfies
\begin{equation}\label{eq:lq}
 \|f(x)-f(x')\|\le L\|x-x'\|,\qquad
 B(f(x),cr)\subset f(B(x,r))\quad (x,x'\in X,\ r>0).
\end{equation}
We call $D=L/c$ the distortion for these constants. Our convention for survival at scale $\varepsilon$
is that every relative neighborhood has diameter at least $\varepsilon$.

\begin{theorem}\label{thm:main}
Let $X,Y$ be Banach spaces and let $f:X\to Y$ satisfy \eqref{eq:lq}.
Then
\[
 \Cz(Y,\varepsilon)\le \Cz(X,\varepsilon/D)
 \quad(\varepsilon>0),\qquad
 \Sz(Y)\le \Sz(X).
\]
More generally, if successive convex Szlenk derivations on $B_{Y^*}$
at positive scales $(d_\beta)_{\beta<\alpha}$ leave a nonempty set,
the derivations on $B_{X^*}$ at scales $(d_\beta/D)_{\beta<\alpha}$
also leave a nonempty set. Here $\alpha$ is any ordinal.
\end{theorem}

In particular, bi-Lipschitz equivalence preserves the entire Szlenk
index. For compact metrizable $K$ and $L$, the spaces $C(K)$ and
$C(L)$ are bi-Lipschitz equivalent if and only if they are linearly
isomorphic. These conclusions answer Problems 19 and 20 of Baudier
and Lancien \cite[Section~8.7]{BL}. We work over the reals. The index
comparison applies also to complex spaces by realification, since
$u\mapsto\operatorname{Re}u$ identifies the complex dual isometrically
and \wst{} homeomorphically with the real dual and preserves convexity.

\paragraph{Earlier bounds.}
Bates, Johnson, Lindenstrauss, Preiss and Schechtman
\cite[Theorem~3.18]{BJLPS} proved that Lipschitz quotients preserve the
Asplund property. After reduction to separable spaces they compare
two scalar pullbacks from an uncountable separated family near points
of Fr\'echet differentiability. Dutrieux \cite[Theorem~6]{Dut} obtained a universal
function of the countable input index bounding the output index. After
Corollary~7 he asked whether one can take the identity, mentioning even
the case of input index $\omega$ for quotients. See also
Lancien \cite[Remark~10]{Lan}. Theorem~\ref{thm:main} gives this bound
and includes uncountable indices.

Godefroy, Kalton and Lancien \cite[Theorem~5.5]{GKL} compared the convex
indices under uniform homeomorphisms. Their convention
\cite[Section~2, p.~3 of the preprint]{GKL} assigns the value $\infty$
to every infinite fixed-scale rank. This yields quantitative information
on the finite ranks and invariance of the threshold $\Sz\le\omega$.
The distinction matters here. Ribe \cite{Ribe} constructed a uniform homeomorphism
from a reflexive space onto a non-Asplund space. In the sequence
space version of this example the source has Szlenk index
$\omega^2$ \cite[Sections~8.7 and 13.2]{BL}.
Basset, Lancien and Proch\'azka \cite[Proposition~6.1]{BLP}
recently used a metric test of a different kind. A bi-Lipschitz embedding of a
countably branching diamond graph into a dual space yields a lower
bound for the convex Szlenk index of its predual.

\paragraph{Method.}
We introduce a derivation on a compact family of scalar Lipschitz
functions. It tests whether two functions near a given function in the
pointwise topology can have increments differing by at least a prescribed
fraction of the radius on each small ball. The test pulls back through
a Lipschitz quotient. Its identification on a Banach space is the main
step.

On a finite-dimensional slice, take a point of differentiability of the
given function. Fix a small disk on which it is almost affine. Pointwise
closeness on a finite net makes both testing functions almost affine
there, with the same slope. The test supplies a point off the disk where
the two functions separate. A constrained support formula converts their
increments into an upper and a lower witness in a common \wst{}
neighborhood. Keeping both witnesses gives the full diameter. The
argument uses only finite-dimensional differentiability and works for
increments dominated by the support function of any \wst{} compact
convex set. This flexibility allows us to repeat the argument through
all ordinal stages.

Section~\ref{sec:metric} proves the metric formula.
Section~\ref{sec:comparison} applies it to spaces and operators.
Section~\ref{sec:smooth} gives a quantitative renorming theorem and
Section~\ref{sec:ck} treats continuous-function spaces, including the
order-preserving question of C\'uth, Havelka, Rondo\v{s} and Sar{\i}
\cite[Question~5.3]{CHRS}.

\section{A metric formula for convex derivations}\label{sec:metric}

For a \wst{} compact $K\subset X^*$ and $d>0$, put
\[
 \begin{split}
 s_d K&=\{p\in K:\diam(K\cap V)\ge d
       \text{ for every \wst{} neighborhood }V\text{ of }p\},\\
 c_d K&=\overline{\co}^{\,w^*}(s_d K).
 \end{split}
\]
Diameter uses the dual norm. We apply $c_d$ to convex sets and take the
convex hull of the empty set to be empty. A sequence of derivations
starts at the specified set at stage zero, applies the derivation with
scale $d_\beta$ at step $\beta+1$, and takes intersections at limits.
At a constant scale $d$ we use superscripts for iterates. The first
empty stages for $s_d,c_d$ are $\Sz(K,d),\Cz(K,d)$, respectively,
with value $\infty$ if no such stage exists. Omitting $d$ takes the
supremum over $d>0$, and writing $X$ in place of $K$ means starting
from $B_{X^*}$. Our convention agrees with \cite{LPR}. For the strict
diameter convention $>d$, each iterate lies between our iterates at
$2d$ and $d$ by monotonicity. Hence both conventions give the same
indices after taking suprema.

\subsection{The metric test}

Let $(M,o)$ be a pointed metric space. On real functions vanishing at
$o$ we use the topology of pointwise convergence. Let $A$ be a compact
convex family with a common Lipschitz bound. For $h\in A$ use the
following test at scale $d>0$.
\begin{equation}\label{eq:test}
 \sup_{\substack{g_1,g_2\in A\cap U\\ y\in B(x,r)}}
  \big[(g_1-g_2)(y)-(g_1-g_2)(x)\big]\ \ge dr .
\end{equation}
For each $x\in M$ this must hold for all sufficiently small $r>0$
and every pointwise neighborhood $U$ of $h$. The cutoff for $r$ may
depend on $x,h$ and is independent of $U$. Let $m_d A$ be the pointwise
closed convex hull of the functions satisfying this test. It is a
compact convex subset of $A$. The operation is monotone under inclusion.
Changing the base point by subtracting the appropriate evaluation
intertwines the operations.

Let $\Omega$ be a nonempty open convex subset of $X$, and fix $o\in\Omega$.
For nonempty \wst{} compact convex $K\subset X^*$ put
\[
 \begin{split}
 H_K(w)&=\max_{q\in K} q(w),\\
 \LL(K)&=\{h:\Omega\to\R : h(o)=0,\
      h(b)-h(a)\le H_K(b-a)\text{ for all }a,b\in\Omega\}.
 \end{split}
\]
Put $\LL(\varnothing)=\varnothing$ and $(Jq)(x)=q(x-o)$.
The family $\LL(K)$ is compact by pointwise closedness and the
common Lipschitz bound $\sup_{q\in K}\|q\|$. Indeed each coordinate
lies in a compact interval. Separation gives
$\LL(K)\cap J(X^*)=JK$, since $\Omega-o$ contains a ball.

\begin{theorem}\label{thm:metric}
Start with $A_0=\LL(K)$ and $K_0=K$. At step $\beta+1$ apply
$m_{d_\beta}$ to $A_\beta$ and $c_{d_\beta}$ to $K_\beta$.
At limits take intersections. For every ordinal stage,
\begin{equation}\label{eq:sandwich}
 JK_\alpha\ \subset\ A_\alpha\ \subset\ \LL(K_\alpha).
\end{equation}
Consequently $A_\alpha\cap J(X^*)=JK_\alpha$, and the two iterations
become empty together.
\end{theorem}

For $K=B_{X^*}$ the initial family consists of all $1$-Lipschitz
functions on $\Omega$ vanishing at $o$. Thus the metric of any open
ball in $X$ suffices for all mixed convex nonemptiness tests. The
definition uses the linear structure of the scalar functions only.

\subsection{Two witnesses on a slice}

We give the one-step argument with two possibly different bounds on
the testing functions. This will also allow comparison of asymptotic
moduli. For a finite-dimensional $F\subset X$, $p\in F^*$ and $\theta>0$,
write
\[
 K[p,F,\theta]=\{q\in K:\|q|_F-p\|\le\theta\}.
\]
If $p$ extends to an element of $K$, then for $v\in X$,
\begin{equation}\label{eq:support}
 \max_{q\in K[p,F,\theta]}q(v)
 =\inf_{z\in F}\big[H_K(v-z)+p(z)+\theta\|z\|\big].
\end{equation}
Indeed each feasible $q$ gives the upper bound by evaluating on
$v-z$ and $z$. For the reverse bound let $b$ exceed the maximum.
Strictly separate the compact convex set
$\{(q|_F-p,q(v)):q\in K\}$ from $\theta B_{F^*}\times[b,\infty)$.
A separating functional smaller on the compact set has positive last
coordinate, since the projections meet and the second set is unbounded
upwards. Normalize it to $(-z,1)$. The separation inequality reads
$H_K(v-z)+p(z)<b-\theta\|z\|$, which proves \eqref{eq:support}.

\begin{lemma}\label{lem:pair}
Let $K_0,K_1,K_2$ be nonempty \wst{} compact convex subsets
of $X^*$, with $K_0\subseteq K_1\cap K_2$. Let
$h\in\LL(K_0)$. Suppose \eqref{eq:test} holds with
$g_i\in\LL(K_i)\cap U$ for $i=1,2$, with the same quantifiers on
$x,r,U$. For each $a,b\in\Omega$ and $\tau>0$ there exists $P\in K_0$
such that
\begin{align}
 P(b-a)&\ge h(b)-h(a)-\tau,\label{eq:slope}\\
 \sup\{\|q_1-q_2\|:q_i\in K_i\cap V\}&\ge d
 \quad\text{for every \wst{} neighborhood }V\ni P.
 \label{eq:pair}
\end{align}
\end{lemma}

\begin{proof}
First fix a finite-dimensional $F$ and $x\in\Omega$ where the
restriction of $h$ to $x+F$ is differentiable, with derivative $p$.
The increment bound gives $p(z)\le H_{K_0}(z)$ for $z\in F$.
By separation in $F^*$, $p$ lies in the restriction image of $K_0$.
We claim that for every $\theta>0$,
\begin{equation}\label{eq:cylinder}
 \sup\{\|q_1-q_2\|:q_i\in K_i[p,F,\theta]\}\ge d.
\end{equation}

Take $M$ bounding the norms in both sets $K_i$ and choose $R\ge1$
with $\theta R\ge2M$. Given $\eta>0$, fix $r>0$ small enough for the
test at $x$, for $x+rRB_X\subset\Omega$ and for
\[
 |h(x+rz)-h(x)-rp(z)|\le\eta r
 \qquad(z\in F,\ \|z\|\le R).
\]
The disk in this estimate is compact. On a finite net including its
center impose pointwise closeness to $h$. Since the Lipschitz constants
are bounded by $M$, we can choose the net and tolerance so that
every $g_i\in\LL(K_i)\cap U$ in the resulting neighborhood satisfies
\[
 |g_i(x+rz)-g_i(x)-rp(z)|\le2\eta r\qquad(z\in F,\ \|z\|\le R).
\]
Now choose the testing functions and a common $y=x+rv$ with $\|v\|<1$
such that
\[
 b_1-b_2>d-\eta,\qquad b_i=\frac{g_i(x+rv)-g_i(x)}r.
\]
For $z\in F$ of norm at most $R$, the increment of $g_1$ from $x+rz$
to $x+rv$ gives
\[
 b_1\le H_{K_1}(v-z)+p(z)+2\eta.
\]
For $\|z\|>R$, evaluation at an extension of $p$ in $K_0$ gives
$H_{K_1}(v-z)+p(z)\ge-M$. Adding $\theta\|z\|$ brings this to at
least $M\ge b_1$. Formula~\eqref{eq:support} now supplies
$q_1\in K_1[p,F,\theta]$ with $q_1(v)\ge b_1-2\eta$.
Apply the same calculation to $-g_2,-p,-K_2$ to get
$q_2\in K_2[p,F,\theta]$ with $q_2(v)\le b_2+2\eta$.
Thus $\|q_1-q_2\|>d-5\eta$. Letting $\eta$ decrease to zero proves
\eqref{eq:cylinder}.

Set $w=b-a$. For every finite-dimensional $F$ containing $w$, we can
find a derivative $p_F$ on the slice $a+F$ such that
\[
 p_F(w)>h(b)-h(a)-\tau.
\]
For $w\ne0$, translate the segment slightly within $a+F$. It stays in
$\Omega$ by compactness and its increment changes by less than $\tau$
for all sufficiently small translations. By Rademacher's theorem and
Fubini's theorem we can choose such a translate on which the slice
derivative exists almost everywhere along the segment. Integration along
the segment gives the claim. For $w=0$ any point of slice differentiability
suffices.

Extend $p_F$ to $P_F\in K_0$. Direct these subspaces by inclusion and
take a \wst{} cluster point $P\in K_0$ of the resulting net. This gives
\eqref{eq:slope}. Given $V$ in \eqref{eq:pair}, choose a basic
neighborhood inside $V$. We can take $F$ containing its finitely many
test vectors and $P_F$ within half the tolerances on them. For sufficiently
small $\theta>0$ both $K_i[p_F,F,\theta]$ then lie in $V$.
Now \eqref{eq:cylinder} proves \eqref{eq:pair}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:metric}]
Suppose \eqref{eq:sandwich} holds at $\beta$ and write $d=d_\beta$.
For $p\in s_d K_\beta$, the linear functions from $JK_\beta$ witness
\eqref{eq:test} at $Jp$. Indeed the preimage of a pointwise neighborhood
under $J$ is a \wst{} neighborhood, and the supremum of a linear
increment on a small ball is its radius times the dual norm.
Continuity and linearity of $J$ give the lower inclusion after taking
closed convex hulls.

For the upper inclusion let $h$ pass the test in $A_\beta$.
Apply Lemma~\ref{lem:pair} with all three sets equal to $K_\beta$.
Then $P\in s_dK_\beta$ and, as $\tau$ is arbitrary,
\[
 h(b)-h(a)\le H_{c_dK_\beta}(b-a).
\]
This also proves that $s_dK_\beta$ is nonempty whenever a function
passes. The bound persists under pointwise closed convex hulls.

The initial inclusions hold by definition. At limits use the fact that
the support functions of nested nonempty compact sets decrease pointwise
to the support function of the intersection. This follows by intersecting
the compact sets on which the evaluation is at least the infimum of the
successive maxima. Once a stage is empty both iterations stay empty.
\end{proof}

\section{Comparison under quotients}\label{sec:comparison}

\subsection{Pullback and mixed scales}

For a map of pointed metric spaces $f:(M,o)\to(N,o')$, write
\[
 (Th)(x)=\frac{h(f(x))-h(f(o))}{L}.
\]
This is linear and pointwise continuous. If $f$ satisfies \eqref{eq:lq}
with distances in place of norms, $T$ maps the unit ball of $\Lip_0(N)$
into that of $\Lip_0(M)$. Here $\Lip_0$ denotes the space of real
Lipschitz functions vanishing at the base point, with the Lipschitz
constant as norm.

\begin{proposition}\label{prop:pull}
If $f$ satisfies \eqref{eq:lq}, then $T(m_d A)\subset m_{d/D}(TA)$
for each compact convex family $A$ with a common Lipschitz bound.
\end{proposition}
\begin{proof}
Let $h$ pass \eqref{eq:test}. For a pointwise neighborhood $V$ of
$Th$, use $T^{-1}V$ at $h$, center $f(x)$ and radius $cr$.
The supremum in the test for $Th$ at $x,r$ is at least $1/L$ times
the resulting supremum, by the ball inclusion. Thus it is at least
$dr/D$ for all sufficiently small $r$ and every $V$. Take closed
convex hulls and use continuity of $T$.
\end{proof}

By monotonicity this inclusion iterates with arbitrary scales.
At limit stages the image of an intersection is contained in the
intersection of the images. Applying Theorem~\ref{thm:metric} to
$X$ and $Y$ gives the mixed comparison of Theorem~\ref{thm:main},
and hence the estimate for $\Cz$ at every scale.
The universal factor multiplying $D$ in the denominator cannot be
reduced. For the identity on $c_0$, every \wst{} neighborhood of zero
in $B_{\ell_1}$ contains $e_n,-e_n$ for all large $n$, so
$0\in c_2 B_{\ell_1}$. Every larger scale empties the ball in one step.

\subsection{From convex to ordinary indices}

We record the comparison needed also for operators. The result for dual
balls of countable index is \cite[Corollary~5.13]{LPR}. We include the
separable reduction for general convex sets to make explicit how the
known results cover arbitrary density.

\begin{proposition}\label{prop:equal}
For every \wst{} compact convex subset $K$ of the dual of a Banach
space, $\Sz(K)=\Cz(K)$.
\end{proposition}
\begin{proof}
Always $\Sz(K)\le\Cz(K)\le\Dz(K)$, where $\Dz$ is the \wst{}
dentability index. Indeed, testing only \wst{} open half-spaces in
the diameter condition leaves a closed convex subset of a convex set,
containing $s_d K$ and hence $c_d K$. This gives the second inequality
by induction. If $\Sz(K)=\infty$ we are done. For
$\Sz(K)\ge\omega^\omega$ an ordinal, Causey's theorem
\cite[Theorem~1(ii)]{CD} gives $\Dz(K)=\Sz(K)$. The choice of strict
or non-strict diameter is immaterial after taking suprema.

Suppose $\alpha=\Sz(K)<\omega^\omega$. If $X$ is separable, use
\cite[Corollary~5.11(1)]{LPR}, since $\alpha\le\omega^n$ for some
positive integer $n$. Assume towards a contradiction that
$p\in c_d^\alpha K$ for some $d>0$. We produce a separable closed
subspace $Z\subset X$ such that restriction $R:X^*\to Z^*$ satisfies
\begin{equation}\label{eq:restrict}
 Rp\in c_{d/2}^\alpha(RK).
\end{equation}

Start by marking $(p,\alpha)$ and collecting no vectors. A mark
$(q,\beta)$ means that $q\in c_d^\beta K$. In countably many rounds
perform all the following requests involving data available at the start
of the round. Lists of vectors are finite and may be empty. Tolerances
are positive rationals, and approximation on a list means that each
evaluation differs by less than the tolerance.
\begin{enumerate}
\item For a mark at a limit ordinal, mark the same point at all earlier
stages.
\item For each $(q,\beta+1)$ and each list of collected vectors and
tolerance, approximate $q$ on the list by a finite convex combination
of elements $v\in s_d(c_d^\beta K)$. Mark each $(v,\beta)$ and flag
it for the next rule.
\item For every flagged $(v,\beta)$, every list and every tolerance,
choose two points of $c_d^\beta K$ approximating $v$ on the list
and differing by more than $d/2$ on some vector of $B_X$.
Mark both at $\beta$ and collect that vector.
\end{enumerate}
All choices are possible by definition. Each round adds only countably
many data, since $\alpha$ is countable. Take $Z$ to be the closed span
of all collected vectors.

Inductively $Rq\in c_{d/2}^\beta(RK)$ at every mark $(q,\beta)$.
The assertion at zero is immediate. Once it holds at $\beta$, the third
rule puts each flagged restriction at that stage in
$s_{d/2}(c_{d/2}^\beta(RK))$. Indeed evaluations on collected vectors
generate the relative \wst{} topology on the bounded set $RK$, and
every finite list eventually occurs. The second rule then gives the
successor assertion by closed convex hulls. The first handles limits.
This proves \eqref{eq:restrict}.

Finally $\Sz(RK)\le\Sz(K)$. For any \wst{} compact $H\subset X^*$,
\[
 s_e(RH)\subset R(s_{e/3}H).
\]
If the fiber of a point in $RH$ misses $s_{e/3}H$, cover that fiber
by finitely many relatively open sets in $H$ of diameter $<e/3$,
each meeting the fiber. Their union contains the inverse image in $H$
of a relative neighborhood of the point, since the image of the
complement is compact. Each point of that neighborhood is within
$e/3$ of its center. Iterate the inclusion, using compact fibers at
limits. This proves the index inequality, so the separable result on
$Z$ contradicts \eqref{eq:restrict}.
\end{proof}

Taking the supremum over scales in the convex comparison and applying
Proposition~\ref{prop:equal} proves the remaining assertion of
Theorem~\ref{thm:main}.

\subsection{Operators and local hypotheses}

The argument needs the ball inclusion only to test differences of
linear functionals on the range. The following form makes this explicit.

\begin{theorem}\label{thm:domination}
Let $\Omega\subset X$ be nonempty, open and convex, and let
$K\subset X^*$ and $P\subset Y^*$ be nonempty \wst{} compact convex
sets. Suppose $f:\Omega\to Y$ and $L,c>0$ satisfy
\begin{align}
 H_P(f(b)-f(a))&\le L H_K(b-a) && (a,b\in\Omega),\label{eq:upper}\\
 \sup_{y\in B(x,r)}|u(f(y)-f(x))|&\ge cr\|u\| &&(u\in Y^*).
 \label{eq:lower}
\end{align}
In \eqref{eq:lower}, for every $x\in\Omega$ the estimate holds for
all sufficiently small $r>0$ simultaneously for all $u$.
Then $\Sz(P)\le\Sz(K)$, and every nonempty mixed convex iteration
on $P$ gives a nonempty one on $K$ at scales multiplied by $c/L$.
\end{theorem}
\begin{proof}
Start with $P$ and $\LL(K)$. The map $u\mapsto Tu$ carries the former
into the latter by \eqref{eq:upper}. Suppose inductively that
$T P_\beta\subset A_\beta$, where $P_\beta$ uses convex derivations and
$A_\beta$ metric derivations at the rescaled levels. For $u\in s_d P_\beta$
and a pointwise neighborhood of $Tu$, its inverse image is a \wst{}
neighborhood of $u$. The supremum of $\|u_1-u_2\|$ there in $P_\beta$
is at least $d$. Apply \eqref{eq:lower} to each difference, interchanging
$u_1,u_2$ as necessary. The supremum in \eqref{eq:test} is at least
$cdr/L$. Taking closed convex hulls gives the next inclusion.
At limits use the same map $T$. Conclude by Theorem~\ref{thm:metric}
and Proposition~\ref{prop:equal}.
\end{proof}

For example, the map $x\mapsto (|x_j|)_j$ on real $\ell_2$ has image
of empty interior but satisfies \eqref{eq:lower} with $c=1/\sqrt2$.
Increase the coordinate magnitudes in the direction of whichever of
the positive and negative parts of $u$ has larger norm.

For a bounded linear operator $A:X\to E$, write
$\Sz(A)=\Sz(A^*B_{E^*})$. The family $\mathcal L_X(A^*B_{E^*})$
consists exactly of the functions vanishing at zero with
$|h(b)-h(a)|\le\|Ab-Aa\|$. Thus the metric of $X$ together with
distances between images under $A$ determines $\Sz(A)$.

\begin{corollary}\label{cor:operators}
Let $A:X\to E$ and $B:Y\to G$ be bounded linear operators.
If $f:X\to Y$ satisfies \eqref{eq:lower} and
$\|Bf(b)-Bf(a)\|\le L\|Ab-Aa\|$ for all $a,b\in X$, then
$\Sz(B)\le\Sz(A)$. In particular this holds when $B\circ f=g\circ A$
for a Lipschitz quotient $f:X\to Y$ and a Lipschitz map $g:E\to G$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:domination} to $A^*B_{E^*}$ and $B^*B_{G^*}$.
\end{proof}

\section{Renorming and summability}\label{sec:smooth}

We apply the two-set form of Lemma~\ref{lem:pair} to the pullback
norm used for Lipschitz equivalences in \cite[Theorem~5.4]{GKL} and
\cite[Section~8.3]{BL}. Exercise~90 of \cite{BL} also notes the
equivalence of this norm for Lipschitz quotients. We show that even
under the local hypothesis \eqref{eq:lower} the norm transfers
asymptotic smoothness with quantitative control.
This complements the lower estimate for the modulus of the target
in terms of the source's Rolewicz modulus in
\cite[Corollary~3.2]{DKLR}, which applies to uniform quotients of
subsets that are Lipschitz at large distances.

For an infinite-dimensional Banach space $X$ the moduli of asymptotic
uniform smoothness and \wst{} asymptotic uniform convexity are
\[
 \begin{split}
 \rr_X(t)&=\sup_{x\in S_X}\ \inf_{\operatorname{codim} Z<\infty}\
       \sup_{z\in S_Z}(\|x+tz\|-1),\\
 \dd_X^*(t)&=\inf_{p\in S_{X^*}}\ \sup_{\dim F<\infty}\
       \inf_{z\in S_{F^\perp}}(\|p+tz\|-1).
 \end{split}
\]
Here $S$ denotes a unit sphere, $Z,F$ are closed subspaces of $X$
and $F^\perp\subset X^*$. The norm is asymptotically uniformly smooth
(AUS) if $\rr_X(t)/t\to0$ as $t\downarrow0$. Equivalently,
$\dd_X^*(t)>0$ for every $t>0$ \cite[Section~5.2]{BL}.

\begin{theorem}\label{thm:renorm}
Let $X,Y$ be infinite-dimensional and let $f:X\to Y$ be $L$-Lipschitz
and satisfy \eqref{eq:lower}. Put $D=L/c$. Give $Y$ the equivalent
norm whose dual is
\[
 N(u)=L^{-1}\Lip(u\circ f),
\]
and denote the resulting space by $Y_f$. For $0\le t\le1$,
\begin{equation}\label{eq:mod}
 \dd_{Y_f}^*(t)\ge\dd_X^*(t/H),\qquad
 \rr_{Y_f}(t/(12H))\le\rr_X(t),
\end{equation}
where $H=2D$. If the given norm of $X$ is AUS, one may take $H=D$.
\end{theorem}

\begin{proof}
By \eqref{eq:lower} and the Lipschitz bound,
$\|u\|/D\le N(u)\le\|u\|$. As a supremum of absolute values of
evaluations, $N$ is \wst{} lower semicontinuous. The polar of its
unit ball therefore gives the asserted norm on $Y$.

We first translate the definition of $\dd_X^*$ into a neighborhood
estimate. If $P\in B_{X^*}$, $0<s<s'$ and
\begin{equation}\label{eq:rad}
 \|P\|(1+\dd_X^*(s))>b\ge1,
\end{equation}
there is a \wst{} neighborhood $V$ of $P$ such that
$\|q-P\|<s'$ for $q\in bB_{X^*}\cap V$.
Indeed, by the definition at $P/\|P\|$, some finite-dimensional $F$
and $\gamma>0$ give $\|P+z\|\ge b+\gamma$ for
$z\in F^\perp$ with $\|z\|=s\|P\|$. Convexity along rays gives the
same inequality at all larger radii. If
$\|(q-P)|_F\|<\min(\gamma,s'-s)$, subtract a norm-preserving
Hahn--Banach extension of this restriction from $q-P$. When
$\|q-P\|\ge s'$, the remaining element of $F^\perp$ has norm at least
$s\|P\|$, forcing $\|q\|>b$.

Fix $0<t\le1$ and $a>\dd_{Y_f}^*(t)$. There exists $u\in Y^*$ with
$N(u)=1$ such that for each finite-dimensional $E\subset Y$ one can
choose $z\in E^\perp$ with
\[
 N(z)=t,\qquad N(u+z)<1+a.
\]
Put $h=Tu$, with base point $0$ in $X$. We have $\Lip(h)=1$.
Use Lemma~\ref{lem:pair} with
\[
 K_0=K_2=B_{X^*},\qquad K_1=(1+a)B_{X^*},\qquad d=t/D.
\]
To verify the test in the lemma, for a prescribed pointwise neighborhood
of $h$ choose $E$ to contain $f(y)-f(0)$ for all the finitely many
test points $y$ in a basic neighborhood. Then $g_1=T(u+z)$ agrees
with $g_2=h$ there. By \eqref{eq:lower}, the supremum of the
\emph{absolute value} of their increment difference on $B(x,r)$ is
at least $cr\|z\|/L\ge rt/D$. This absolute-value version suffices
in Lemma~\ref{lem:pair}. If the chosen difference has negative sign,
interchange the two functions together with their sets for the estimate
\eqref{eq:cylinder}, whose conclusion is symmetric.

Since $\Lip(h)=1$, for every $0<\tau<1$ take an increment with quotient
greater than $1-\tau/2$. In \eqref{eq:slope} allow error $\tau/2$
times its length. We obtain $P\in B_{X^*}$ of norm $>1-\tau$ with
\begin{equation}\label{eq:two-radii}
 \sup\{\|q-q'\|:q\in (1+a)B_{X^*}\cap V,\ q'\in B_{X^*}\cap V\}
 \ge t/D
\end{equation}
for every \wst{} neighborhood $V$ of $P$.

If $a<\dd_X^*(t/(2D))$, choose $0<s<s'<t/(2D)$ with
$\dd_X^*(s)>a$, using continuity of the modulus. For small enough
$\tau$, \eqref{eq:rad} holds with $b=1+a$. Both points in
\eqref{eq:two-radii} then lie within $s'$ of $P$ for a suitable $V$,
a contradiction. If $X$ is AUS and $a<\dd_X^*(t/D)$, choose instead
$0<s<s'<t/D$ with $\dd_X^*(s)>a$. For $q$ use these radii with
$b=1+a$. For $q'$ use $b=1$ and radii $0<v<v'<t/D-s'$.
Since $\dd_X^*(v)>0$, taking $\tau$ small makes both estimates valid.
Intersect the neighborhoods to contradict \eqref{eq:two-radii}.
This proves the first inequality of \eqref{eq:mod}.

For $\varphi^\star(s)=\sup_{0\le t\le1}(st-\varphi(t))$ the duality
inequalities of \cite[Corollary~5.2.11]{BL} give, for $0\le s\le1$,
\[
 \rr_{Y_f}(s/(12H))\le(\dd_{Y_f}^*)^\star(s/(6H))
 \le(\dd_X^*)^\star(s/6)\le\rr_X(s).
\]
The middle inequality follows by substituting $t/H$ in the supremum
and enlarging the interval to $[0,1]$. This proves the second assertion.
\end{proof}

Recall that $X$ has $q$-summable Szlenk index if the sums
$\sum_{i=1}^n d_i^q$ are uniformly bounded over finite lists with
$s_{d_n}\cdots s_{d_1}B_{X^*}\ne\varnothing$. Changing between the two
diameter conventions costs at most a factor of two in each scale.

\begin{corollary}\label{cor:summable}
Lipschitz quotients preserve the existence of an equivalent AUS norm
with $\rr(t)=O(t^p)$ for each $1<p<\infty$, and of an equivalent
asymptotically uniformly flat norm. They also preserve $q$-summability
of the Szlenk index for every $1\le q<\infty$.
\end{corollary}

\begin{proof}
Finite-dimensional spaces have the stated properties, with the usual
zero asymptotic moduli. A Lipschitz image of a finite-dimensional space
has finite Hausdorff dimension. We may therefore consider infinite-dimensional
spaces. The first assertions follow from Theorem~\ref{thm:renorm}
applied after renorming the source. Flatness means that $\rr$ vanishes
on some interval $[0,t_1]$ with $t_1>0$.

For $q=1$, use Theorem~\ref{thm:main} and the characterization
$\Cz(X,d)=O(d^{-1})$ as $d\downarrow0$
from \cite[Theorem~4.10]{GKL} in the separable case and
\cite[Theorem~6.7.8]{BL} in general.
For $q>1$ put $p=q/(q-1)$. By \cite[Theorem~6.6.3]{BL},
$q$-summability is equivalent to the existence of constants $M\ge1,C>0$
such that for each $0<t_0\le1$ there is a norm $|\cdot|$ with
\[
 M^{-1}\|\cdot\|\le|\cdot|\le M\|\cdot\|,\qquad
 \rr_{|\cdot|}(t)\le Ct^p\quad(t\ge t_0).
\]
See also \cite[Theorems~6.5--6.7]{CFL} for invariance results under
two-sided nonlinear equivalences. With any such norm on $X$ the map
satisfies \eqref{eq:lq} with constants $ML,c/M$. The norms obtained
on $Y$ are uniformly equivalent to its original norm. Put $B=24M^2D$.
For $t_0\le t\le1/B$, \eqref{eq:mod} gives
$\rr_{Y_f}(t)\le C(Bt)^p$. For $t>1/B$ use
$\rr_{Y_f}(t)\le t\le B^{p-1}t^p$. This gives the required family
on $Y$.
\end{proof}

\section{Spaces of continuous functions}\label{sec:ck}

Throughout this section compact spaces are Hausdorff and $C(K)$ is real.
Write $K^{(\alpha)}$ for the Cantor--Bendixson derivatives, obtained
by removing isolated points and intersecting at limits. Write $\hgt K$
for the least $\alpha$ with $K^{(\alpha)}=\varnothing$, or $\infty$
for a nonscattered space. By Causey's computation
\cite[abstract and Corollary~4.2]{CK}, for nonempty scattered $K$,
\[
 \Sz(C(K))=\min\{\omega^\xi:\hgt K\le\omega^\xi\}.
\]
For nonscattered $K$ the index is infinite. Thus a Lipschitz quotient
$C(K)\to C(L)$ compares the heights rounded up to powers of $\omega$,
including uncountable heights. This gives an explicit bound in the
setting of \cite[Corollary~8]{Dut}.

For infinite compact metrizable $K$, recall the following classification
\cite[Theorems~2.1, 2.14 and 2.15]{Ros}, \cite[Section~5]{Lan}.
If $K$ is countable, the Bessaga--Pe{\l}czy\'nski classification and
Samuel's computation give, for some countable ordinal $\xi$,
\begin{equation}\label{eq:class}
 C(K)\simeq C([0,\omega^{\omega^\xi}]),\qquad
 \Sz(C(K))=\omega^{\xi+1}.
\end{equation}
Here $\simeq$ denotes linear isomorphism. For uncountable $K$,
Milutin's theorem gives $C(K)\simeq C[0,1]$.

\begin{corollary}\label{cor:class}
For compact metrizable $K,L$, the following conditions are equivalent.
\begin{enumerate}
\item $C(L)$ is a Lipschitz quotient of $C(K)$.
\item There is a bounded linear surjection $C(K)\to C(L)$.
\item If both compacta are infinite, $\Sz(C(L))\le\Sz(C(K))$.
If either is finite, $\dim C(L)\le\dim C(K)$.
\end{enumerate}
Moreover $C(K)$ and $C(L)$ are bi-Lipschitz equivalent if and only if
they are linearly isomorphic.
\end{corollary}
\begin{proof}
Necessity follows from Theorem~\ref{thm:main} and monotonicity of
Hausdorff dimension under Lipschitz maps. Every infinite-dimensional
space has infinite Hausdorff dimension since it contains subspaces of
every finite dimension. A finite-dimensional target of admissible
dimension is a linear quotient by Hahn--Banach.

For two infinite countable compacta, restrict from the larger canonical
interval in \eqref{eq:class} to the smaller one. For an uncountable
source use Milutin's theorem. If the target compactum is countable,
it embeds as a closed subset of $[0,1]$, so restriction is onto by
Tietze extension. Indeed, balls of radii avoiding the countable set
of distances from their center give a clopen base. A countable clopen
base gives an embedding into the Cantor set by its indicator functions.
Finally every bounded linear surjection is a Lipschitz quotient by
the open mapping theorem. For bi-Lipschitz equivalence use
Theorem~\ref{thm:main} in both directions and the classification above,
or equality of dimensions in the finite case.
\end{proof}

\subsection{More general sources}

Recall that an $\Linf$ space admits a constant $\lambda$ such that
each finite-dimensional subspace is contained in a finite-dimensional
subspace $E$ at Banach--Mazur distance at most $\lambda$ from
$\ell_\infty^{\dim E}$.

\begin{theorem}\label{thm:lin}
Let $X$ be an infinite-dimensional separable $\Linf$ space and let
$K$ be infinite compact metrizable. Then $C(K)$ is a Lipschitz
quotient of $X$ if and only if $\Sz(C(K))\le\Sz(X)$, and this is
equivalent to the existence of a bounded linear surjection $X\to C(K)$.
\end{theorem}
\begin{proof}
It remains to show that the index inequality implies the existence
of a linear surjection. If $X^*$ is nonseparable, Stegall's theorem
\cite{Ste}, in the form stated in \cite[p.~145]{AB}, gives a quotient
onto $C[0,1]$. Apply Corollary~\ref{cor:class}.

If $X^*$ is separable, $X$ is Asplund, so the index inequality forces
$K$ to be countable. Take $\xi$ as in \eqref{eq:class}. Then
$\Sz(X)>\omega^\xi$. By the theorem of Alspach and Benyamini
\cite[Theorem~1]{AB}, in the form of \cite[Theorem~8]{Lan}, $X$
has a quotient isomorphic to $C([0,\omega^{\omega^\xi}])$.

For clarity we check the convention in the original theorem.
Set $\alpha=\omega^\xi$ and choose $d>0$ with
$s_d^\alpha B_{X^*}\ne\varnothing$. In \cite[Section~1]{AB} the
fixed-scale index is the last nonempty stage of sets $P_\beta(e)$
starting from $B_{X^*}$, with intersections at limits. Membership of
$u$ at a successor is witnessed by $u_n\in P_\beta(e)$ converging
\wst{} to $u$ and weakly null $x_n\in B_X$ with $\lim u_n(x_n)\ge e$.
We have
\[
 s_d^\beta B_{X^*}\subset P_\beta(d/8).
\]
Indeed, at a successor choose $u_n$ in the preceding ordinary stage
converging \wst{} to $u$ with $\|u_n-u\|>d/3$, using metrizability.
For each finite-dimensional $F\subset X^*$ eventually
$\dist(u_n-u,F)>d/7$. Otherwise approximants in $F$ with errors at
most $d/7+o(1)$ have a norm-convergent subsequence with limit of norm
at most $d/7$ by \wst{} lower semicontinuity. This would give
$\limsup\|u_n-u\|\le2d/7$ along that subsequence.

Take increasing finite-dimensional $F_j$ containing $u$ with norm-dense
union in $X^*$. Along a subsequence choose
$x_j\in B_X\cap{}^\perp F_j$ with $u_{n_j}(x_j)>d/7$.
This uses $\|u_{n_j}|_{{}^\perp F_j}\|=\dist(u_{n_j},F_j)$ by
Hahn--Banach. Then $x_j\to0$ weakly, and we may pass to a further
subsequence on which the evaluations converge. This proves the
successor step. The other stages are immediate. Thus the original
index is at least $\alpha$ at scale $d/8$, as required for the
quotient onto $C([1,\omega^\alpha])$. The intervals starting at $0$
and at $1$ here are order isomorphic.
\end{proof}

\subsection{Order-preserving maps}

C\'uth, Havelka, Rondo\v{s} and Sar{\i} \cite[Question~5.3]{CHRS}
asked about the Szlenk index and the height of the compactum under
order-preserving bi-Lipschitz bijections for countable compacta.
Only the forward map is required to preserve order. Theorem~\ref{thm:main}
gives equality of indices. For height we prove a directional inequality
on all closed superlevel sets of positive increments.

\begin{theorem}\label{thm:height}
Let $K,L$ be nonempty compact spaces. Suppose $F:C(K)\to C(L)$ is
order-preserving and for every $t>0$ there is $m(t)>0$ such that
\[
 h\ge0,\quad\|h\|\ge t
 \quad\Longrightarrow\quad
 \|F(x+h)-F(x)\|\ge m(t)\qquad(x\in C(K)).
\]
Then for every $x\in C(K)$, $h\ge0$ and $t>0$,
\begin{equation}\label{eq:level}
 \hgt\{h\ge t\}\le
 \hgt\{F(x+h)-F(x)\ge m(t)\}.
\end{equation}
In particular $\hgt K\le\hgt L$. The hypothesis on increments holds
for any injection with uniformly continuous inverse on its image.
\end{theorem}

\begin{proof}
We adapt the disjoint-support argument for positive linear embeddings
in \cite[Proposition~2.3]{CHRS}. The point is to evaluate successive
increments at changing base points so that their sum telescopes.

Write $S,T$ for the closed level sets on the two sides of
\eqref{eq:level}. We prove $S^{(\alpha)}\ne\varnothing\Rightarrow
T^{(\alpha)}\ne\varnothing$ simultaneously for all $x,h$.
At zero this follows by positivity and attainment of the norm. At
limits use compactness of the nested derivatives.

Suppose $S^{(\alpha+1)}\ne\varnothing$ and fix an accumulation point
$k$ of $S^{(\alpha)}$. Choose pairwise disjoint open sets $U_i$
containing points $k_i\in S^{(\alpha)}$, $i\ge1$. To do this, inside
the current neighborhood of $k$ take disjoint open neighborhoods
of $k$ and of another point $k_i$ of $S^{(\alpha)}$. Keep the first
for the next step and use the second as $U_i$. Choose continuous
$0\le\phi_i\le1$ supported in $U_i$ and equal to one near $k_i$.
Then $h_i=h\phi_i$ satisfies $k_i\in\{h_i\ge t\}^{(\alpha)}$, since
the two level sets agree near $k_i$ and derivation is local on open sets.

Set $x_0=x$, $x_i=x_{i-1}+h_i$ and $b_i=F(x_i)-F(x_{i-1})$.
The supports are disjoint, so $x\le x_n\le x+h$ and
\[
 b_i\ge0,\qquad \sum_{i=1}^n b_i=F(x_n)-F(x)\le F(x+h)-F(x).
\]
Induction at $x_{i-1}$ gives
$y_i\in\{b_i\ge m(t)\}^{(\alpha)}\subset T^{(\alpha)}$.
Each point occurs at most $\|F(x+h)-F(x)\|/m(t)$ times.
Thus the compact set $T^{(\alpha)}$ is infinite and has an accumulation
point. This proves \eqref{eq:level}. Take $h=\mathbf1$ and $t=1$
to obtain the height inequality.
\end{proof}

\begin{corollary}\label{cor:positive}
For infinite compact metrizable $K,L$, the following conditions are equivalent.
\begin{enumerate}
\item There is an order-preserving bi-Lipschitz bijection $C(K)\to C(L)$.
\item $\Sz(C(K))=\Sz(C(L))$ and $\hgt K\le\hgt L$.
\item There is a positive linear isomorphism $C(K)\to C(L)$.
\end{enumerate}
\end{corollary}
\begin{proof}
Theorems~\ref{thm:main} and~\ref{thm:height} give the second condition
from the first. Equal indices give a linear isomorphism and place
the compacta together in the countable or the uncountable case.
For countable compacta use \cite[Theorem~A]{CHRS}. For uncountable
compacta use the positive version of Milutin's theorem
in \cite{LMRS}. A positive linear isomorphism is an order-preserving
bi-Lipschitz bijection.
\end{proof}

If either compactum is finite, the criterion is equality of finite
cardinalities. Height can increase strictly even in the linear case.
Indeed $[1,\omega]$ and $[1,\omega^2]$ have heights two and three
and common Szlenk index $\omega$, so \cite[Theorem~A]{CHRS} gives a
positive isomorphism in that direction.
For infinite compact $K,L$ with $K$ metrizable,
Theorem~\ref{thm:height} and \cite[Corollary~A]{CHRS} show that an
order-preserving bi-Lipschitz embedding $C(K)\to C(L)$ exists exactly
when a positive linear embedding exists. This equivalence extends to
finite compacta by a dimension argument. A finite $L$ excludes an
infinite $K$ by Hausdorff dimension. For finite $K$, either embedding
exists exactly when $|K|\le |L|$. For sufficiency send the coordinate
vectors to nonnegative norm-one functions with disjoint supports in $L$.


\begin{thebibliography}{99}

\bibitem{AB}
D.~E. Alspach and Y.~Benyamini,
$C(K)$ quotients of separable $\mathcal L_\infty$ spaces,
\emph{Israel J. Math.} \textbf{32} (1979), 145--160.
\doi{10.1007/BF02764911}.

\bibitem{BLP}
E.~Basset, G.~Lancien and A.~Proch\'azka,
On metric characterizations of tree and fragmentability indices of Banach spaces,
\arx{2605.28311} (2026).

\bibitem{BJLPS}
S.~M. Bates, W.~B. Johnson, J.~Lindenstrauss, D.~Preiss and G.~Schechtman,
Affine approximation of Lipschitz functions and nonlinear quotients,
\emph{Geom. Funct. Anal.} \textbf{9} (1999), 1092--1127.
Preprint entitled \emph{Nonlinear quotients}, \arx{math/9711206}.

\bibitem{BL}
F.~P. Baudier and G.~Lancien,
\emph{Asymptotic and nonlinear geometries of Banach spaces and their interactions},
Cours Sp\'ecialis\'es \textbf{33}, Soci\'et\'e Math\'ematique de France, 2026.
Numbering as in \arx{2512.00817v1}.

\bibitem{CK}
R.~M. Causey,
Szlenk and $w^*$-dentability indices of $C(K)$,
\emph{J. Math. Anal. Appl.} \textbf{447} (2017), 834--845.
\arx{1605.01969}.

\bibitem{CD}
R.~M. Causey,
A note on the relationship between the Szlenk and $w^*$-dentability indices of
arbitrary $w^*$-compact sets,
\emph{Positivity} \textbf{21} (2017), 1507--1525.
\arx{1608.03668}.

\bibitem{CFL}
R.~M. Causey, A.~Fovelle and G.~Lancien,
Asymptotic smoothness in Banach spaces, three-space properties and applications,
\emph{Trans. Amer. Math. Soc.} \textbf{376} (2023), 1895--1928.
\arx{2110.06710v2}.

\bibitem{CHRS}
M.~C\'uth, J.~Havelka, J.~Rondo\v{s} and B.~Sar{\i},
The classification of $C(K)$ spaces for countable compacta by positive isomorphisms,
\arx{2601.11463v2} (2026).

\bibitem{DKLR}
S.~J. Dilworth, D.~Kutzarova, G.~Lancien and N.~L. Randrianarivony,
Asymptotic geometry of Banach spaces and uniform quotient maps,
\emph{Proc. Amer. Math. Soc.} \textbf{142} (2014), 2747--2762.
\arx{1209.0501}.

\bibitem{Dut}
Y.~Dutrieux,
\href{https://dml.cz/handle/10338.dmlcz/119280}{Lipschitz-quotients and the Kunen-Martin Theorem},
\emph{Comment. Math. Univ. Carolin.} \textbf{42} (2001), 641--648.

\bibitem{GKL}
G.~Godefroy, N.~J. Kalton and G.~Lancien,
Szlenk indices and uniform homeomorphisms,
\emph{Trans. Amer. Math. Soc.} \textbf{353} (2001), 3895--3918.
\arx{math/9911017}.

\bibitem{LMRS}
J.~Laguna-Ricart, G.~Mart\'inez-Cervantes, J.~Rondo\v{s} and A.~Salguero-Alarc\'on,
A positive version of Miljutin's theorem,
\arx{2609.14148v3} (2026).

\bibitem{Lan}
G.~Lancien,
\href{https://rac.es/ficheros/doc/00225.pdf}{A survey on the Szlenk index and some of its applications},
\emph{RACSAM} \textbf{100} (2006), 209--235.

\bibitem{LPR}
G.~Lancien, A.~Proch\'azka and M.~Raja,
Szlenk indices of convex hulls,
\emph{J. Funct. Anal.} \textbf{272} (2017), 498--521.
\arx{1504.06997v3}.

\bibitem{Ribe}
M.~Ribe,
Existence of separable uniformly homeomorphic nonisomorphic Banach spaces,
\emph{Israel J. Math.} \textbf{48} (1984), 139--147.
\doi{10.1007/BF02761159}.

\bibitem{Ros}
H.~P. Rosenthal,
\href{https://web.ma.utexas.edu/users/rosenthl/pdf-papers/92.pdf}{The Banach spaces $C(K)$},
in \emph{Handbook of the Geometry of Banach Spaces}, vol.~2,
North-Holland, Amsterdam, 2003, Chapter~36.

\bibitem{Ste}
C.~Stegall,
Banach spaces whose duals contain $\ell_1(\Gamma)$ with applications to the study
of dual $L_1(\mu)$ spaces,
\emph{Trans. Amer. Math. Soc.} \textbf{176} (1973), 463--478.
\doi{10.1090/S0002-9947-1973-0315404-3}.

\end{thebibliography}
\end{document}